\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Sharp local obstructions to tropical Monge--Amp\`ere equations}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Sharp Local Obstructions to Tropical Monge--Amp\`ere Equations and the Tropical Calabi--Yau Conjecture},
  pdfkeywords={Tropical Monge--Amp\`ere equations, balanced fans, wall-crossing, tropical intersections, local obstructions}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\MA}{\operatorname{MA}}
\newcommand{\LConv}{\operatorname{LConv}}
\newcommand{\CPSH}{\operatorname{CPSH}}
\newcommand{\PSH}{\operatorname{PSH}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Lin}{\operatorname{Lin}}
\newcommand{\rk}{\operatorname{rk}}

\newcommand{\Cone}{\operatorname{cone}}

\newcommand{\dd}{\boldsymbol\partial\overline{\boldsymbol\partial}}

\allowdisplaybreaks[2]
\begin{document}
\title{Sharp Local Obstructions to Tropical Monge--Amp\`ere Equations and the Tropical Calabi--Yau Conjecture}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
We prove the necessity direction of the tropical Calabi--Yau conjecture of Amini--Piquerez--Wu, completing the solvability classification in their analytic framework. The key is a local characterization: a positive balanced rational fan admits a nonnegative locally convex homogeneous rational piecewise linear function of positive top Cartier degree with positively dependent zero directions if and only if its vertex is not regular in codimension one. For a fan of dimension $d$ and span dimension $n$, at most $n-d+2$ zero directions suffice, and this bound is sharp. The proof uses transverse sections, wall-crossing, and a perturbation inside a single maximal cone. At every nonregular point, the local construction yields open families of nonsolvable atomic measures with at most $n-d+2$ atoms, which may be supported in flat chart interiors, as well as nonsolvable smooth densities. The passage to global measures uses flat-chart masses and weak continuity, rather than an identification of singular analytic masses with Cartier degrees. For tropical hypersurfaces, the resulting criterion is expressed in terms of local Newton polytopes.
\end{abstract}


\section{Introduction}
\paragraph{Background and the problem.}
The classical Calabi--Yau theorem, proved by Yau \cite{Yau}, gives, on a compact K\"ahler manifold, a unique K\"ahler metric in a fixed class with a prescribed smooth positive volume form of the appropriate total mass. Its analytic formulation is a complex Monge--Amp\`ere equation. The corresponding existence problem also arises in non-Archimedean geometry: Chambert-Loir \cite{CL} constructed measures associated with metrized line bundles, and Boucksom--Favre--Jonsson \cite{BFJ} established existence and uniqueness for non-Archimedean Monge--Amp\`ere equations under hypotheses on the field, variety and support of the measure. Tropical analogues are motivated in part by the desire to understand these potentials on polyhedral models of degenerating Calabi--Yau varieties.

The requisite polyhedral intersection calculus was developed by Allermann--Rau \cite{AR63}; Botero--Burgos Gil--Sombra \cite{BGS} subsequently studied convexity and continuity properties on balanced polyhedral spaces. In 2026, Botero--Mazzon--Pille-Schneider \cite{BMPS} developed an intersection-theoretic Monge--Amp\`ere theory with a variational existence criterion and examples where orthogonality fails (the envelope measure need not be carried by the contact set). In particular, their Examples~6.23 and~6.24 concern a union of two axes and the Bergman fan of $U_{3,4}$ with a reference function that is not strictly convex, respectively. These examples demonstrate why convex analysis on singular polyhedral spaces cannot simply be reduced to ordinary Euclidean convexity. Our finite arguments use Cartier intersection theory, whereas the global equation below is taken in a different, locally convex analytic framework; we do not identify the two global theories.

Amini--Piquerez--Wu (APW) \cite{APW} developed that analytic framework in October 2026, including plurisubharmonic functions, regularization and Monge--Amp\`ere measures on tropical varieties. Let $X$ be a compact prek\"ahler tropical variety of pure dimension $d$ and let $\omega$ be strongly semipositive in their sense. Here prek\"ahler means that $X$ admits a K\"ahler form. Strong semipositivity, which holds for K\"ahler forms, permits local convex functions on the open part $X_o$ to be realized, up to positive scaling and an affine term, by global potentials. Set $V_\omega=\deg(\omega^d)>0$. The problem is whether, for every nonnegative Radon measure $\mu$ of mass $V_\omega$ compactly supported in $X_o$, one can solve
\begin{equation}\label{eq:ma}
 \MA_\omega(\varphi)=(\omega+\dd\varphi)^d=\mu,
 \qquad \varphi\in\CPSH_\omega(X).
\end{equation}
Here $\CPSH_\omega(X)$ denotes the continuous $\omega$-plurisubharmonic functions. Locally on $X_o$, this means that the sum of $\varphi$ and a local potential of $\omega$ is locally convex. APW connect solutions of this equation with non-Archimedean potentials by means of strongly faithful tropicalizations \cite[Section~12]{APW}. In contrast to the classical smooth K\"ahler setting, tropical singularities may obstruct existence even when the mass constraint is satisfied.

APW proved uniqueness up to constants \cite[Theorem~8.1]{APW} and universal existence when every point of $X_o$ is regular in codimension one \cite[Theorem~10.4]{APW}. They also proved nonexistence for some measures when a two-dimensional star fan at a codimension-two face satisfies their condition (G) \cite[Definition~11.1 and Theorem~11.4]{APW}. This condition requires that the fan span a space of dimension $n\ge3$ and that every quotient by an $(n-2)$-dimensional subspace have two-dimensional image. It allows their positive-dependence construction to produce a full-rank projection. Their Conjecture~11.12 asks whether the actual criterion is regularity alone, with no condition (G). The purpose of this paper is to prove the missing necessity direction and to quantify the local obstruction responsible for it.

\paragraph{The local geometric problem.}
Let $Z$ be a finite positive balanced rational fan of pure dimension $d$, spanning a real space $E$ of dimension $n$. A generalized tropical line is a one-dimensional fan whose primitive generators have a one-dimensional relation space, generated by the positive balancing relation. The vertex is \emph{regular in codimension one} if its weighted fan germ is integrally affinely isomorphic to the product of a $(d-1)$-dimensional linear space and a generalized tropical line, including the ordinary linear case. This is the convention of \cite[Definition~10.1 and Section~2.1.1]{APW} for integer weights; our finite theory also allows strictly positive real weights. No unimodularity or matroidal smoothness is required. In what follows ``regular'' always refers to this specific notion. The integral-affine chart changes of \cite[Section~2.1.3]{APW} preserve the intrinsic span dimension, rational zero configurations and finite intersection degrees.

On a fan, a locally convex function has a local affine lower support at every point; it need not be the restriction of a convex function on the ambient space. We call a nonnegative locally convex rational homogeneous piecewise linear (PL) function $u$, together with nonzero rational vectors $z_i\in Z$ and positive rational coefficients $\lambda_i$, a \emph{local obstruction certificate} if
\[
 \deg(u^d\cdot[Z])>0,\qquad u(z_i)=0,\qquad
 \sum_i\lambda_i z_i=0.
\]
The degree is the finite Cartier intersection number with the convex-positive sign convention. The relation among the zero directions prevents a strict affine lower support at the vertex: a linear form strictly negative on all the $z_i$ would contradict their positive relation. This is the geometric reason a certificate can obstruct solvability. Once a certificate is realized by a global potential carrying positive mass at the center, upper constraints at the zero directions already force a constraint at the center, even though no measure is prescribed there. We make this mechanism precise in Section~\ref{sec:global}. Our first theorem characterizes exactly the fans on which such a certificate exists.

\Needspace{9\baselineskip}
\begin{theorem}\label{thm:pointwise62}
Let $Z$ be any finite positive balanced rational fan of pure dimension $d\ge1$ spanning $E$ of dimension $n$. The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item The vertex is not regular in codimension one under the convention just specified.
\item There is a local obstruction certificate at the vertex.
\end{enumerate}
Moreover, at most $n-d+2$ rational zero directions with strictly positive rational relation coefficients are necessary. In particular no nearby transverse point needs to be selected, and no hypothesis of punctured regularity or codimension-one connectivity is imposed.
\end{theorem}

Theorem~\ref{thm:sharp63} proves that $n-d+2$ cannot be decreased for any $d\ge1$ and $n\ge d+1$. Its extremal fans admit no ambient convex certificate. This sharpness concerns the finite obstruction mechanism, and does not assert a lower bound for the support of every nonsolvable measure.

\paragraph{Why local convexity matters.}
Consider the curve fan with primitive rays $(1,0)$, $(0,1)$, $(-1,-1)$ and $(1,2)$, of weights $2,1,3,1$. These weights balance. Set $u$ equal to zero on the first three generators and one on the fourth, and extend homogeneously. The zero form supports $u$ at the origin, and $u$ is affine on each open ray, so it is locally convex. Its degree is one, and the first three generators sum to zero. Yet it has no ambient convex extension: the convex hull of the three zero rays is $\R^2$, so a convex extension would have to be nonpositive everywhere, contrary to the value one on the fourth ray. In particular, a proof restricted to ambient convex functions cannot establish the entire classification (see also Theorem~\ref{thm:sharp63}).

\paragraph{The global classification.}
Write $\mathcal R\subset X_o$ for the locus regular in codimension one and let $Z_x$ be the tangent fan at $x\in X_o$, of intrinsic span dimension $n_x$. We work under the standing conventions of \cite[Section~2.1]{APW}, in particular the existence of a rational simplicial polyhedral structure on $X$. The measure in \eqref{eq:ma} is the APW global Monge--Amp\`ere measure; no identification with a general singular Cartier mass is assumed. A \emph{regular smooth density} means a finite sum of nonnegative smooth densities in open top-dimensional affine chart interiors, each compactly supported there and extended by zero.

\Needspace{10\baselineskip}
\begin{theorem}\label{thm:main}
Let $X$ be a connected compact prek\"ahler tropical variety of pure dimension $d\ge1$ in the analytic setting of \cite{APW}, with positive integer tropical weights and a rational simplicial polyhedral structure. Let $\omega$ be strongly semipositive. The following are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\mathcal R=X_o$.
\item Every nonnegative Radon measure of mass $V_\omega$ compactly supported in $X_o$ has a continuous $\omega$-psh solution of \eqref{eq:ma}, unique up to constants.
\item Every positive finite atomic measure of mass $V_\omega$ supported in $X_o$ has a continuous $\omega$-psh solution of \eqref{eq:ma}.
\item Every measure of mass $V_\omega$ with a regular smooth density has a continuous $\omega$-psh solution of \eqref{eq:ma}.
\end{enumerate}
If $x\in X_o\setminus\mathcal R$ and $U\subset X_o$ is any open neighborhood of $x$, there are a finite nonempty set $S=\{p_1,\ldots,p_N\}\subset U\setminus\{x\}$ and numbers $b_i\ge0$ with $\sum_i b_i<V_\omega$, such that $N\le n_x-d+2$, where $n_x=\dim\Span Z_x$ and $Z_x$ is the tangent fan. None of the measures
\begin{equation}\label{eq:family}
 \mu=\sum_{i=1}^N a_i\delta_{p_i},\qquad
 a_i>b_i,\qquad \sum_i a_i=V_\omega
\end{equation}
has a continuous $\omega$-psh solution; these mass vectors form a nonempty relatively open simplex. One can also choose at most $n_x-d+2$ distinct support points in top-dimensional affine chart interiors in $U$, with a relatively open neighborhood of positive mass vectors giving nonsolvable data. Moreover, there is a nonsolvable measure of mass $V_\omega$ with regular smooth density compactly supported in $U\cap\mathcal R$.
\end{theorem}

The equivalence of (i) and (ii) establishes Conjecture~11.12 of \cite{APW} in its standing analytic setting. The sufficiency direction and uniqueness are precisely the results of APW cited above. The new contributions are the necessity direction, the pointwise finite classification and sharp bound, and the localized tests in (iii)--(iv). In particular, at a singular point it is not necessary to put any of the atoms of the target measure on the singular locus itself.

\paragraph{Proof strategy and organization.}
The method has two distinct parts. First, Sections~\ref{sec:constructions} and~\ref{sec:pointwise62} establish the geometric classification using only finite tropical intersection theory. APW already use positive dependences and rank-preserving projections in their two-dimensional argument \cite[Propositions~11.6--11.7]{APW}. We replace condition (G) by a section-counting argument valid in arbitrary dimension. In a codimension-one connected component, a transverse section of dimension one inherits positive balancing weights. If its rays have deficient rank, a projection yields a certificate; if they have a redundant positive relation, a perturbation in a single maximal cone yields one. In the absence of certificates every nonempty transverse section must therefore have the same number of rays. On a line-free fan, moving the section across a suitable facet changes that number. Removing the common lineality and treating fans containing a line reduce the remaining cases to this contradiction. The same finite theory gives the optimal number of directions.

Second, Section~\ref{sec:global} transfers the explicit certificates to the global equation. We adapt the moving-atom construction of \cite[Lemma~8.5]{APW} to the prescribed zero configurations, using ordinary flat-chart masses and weak continuity of the global operator. Then, in the spirit of \cite[Lemma~9.4 and Theorem~9.2]{APW}, a finite envelope has positive mass at a center outside its constrained support; ordered contact comparison converts this mass deficit into an open family of nonsolvable measures. Uniform estimates for moving constraints permit the support to be moved into flat interiors; compactness on fixed supports then allows the data to be smoothed. We do not use an analytic mass formula for arbitrary PL functions on singular fans. Section~\ref{sec:hyp-application} gives a concrete application: for a tropical hypersurface the criterion reduces to its local Newton polytopes being segments or triangles.

\section{Local obstruction constructions}\label{sec:local}\label{sec:constructions}
\subsection{Certificates and finite intersections}
The local argument requires only the degree of an iterated Cartier intersection. It is useful to keep this finite invariant separate from the analytic Monge--Amp\`ere measure of a global potential, which will enter only in Section~\ref{sec:global}.

Throughout the local theory, $Z=|\Sigma|$ is the support of a finite pure-dimensional rational fan with strictly positive weights, satisfying the balancing condition at every facet. We use its linear span $E$ with the induced lattice $N$. Subdivisions carry the induced weights; one may choose a pointed simplicial presentation. The finite results are valid for positive real weights: on a fixed rational fan the balancing equations have rational coefficients, so their real solution space is spanned by rational solutions. The intersection operations, initially defined for integral cycles, therefore extend by linearity to real balanced cycles; strict positivity refers to the given initial weights. The real-weight extension is only a statement of finite intersection theory. In the global application we use exclusively the positive-integer-weight tropical varieties of \cite[Section~2.1]{APW}; no analytic extension to arbitrary real weights is asserted.

A continuous function on $Z$ is locally convex if at each point it admits a local affine lower support, in the sense of \cite[Definition 3.1]{APW}. Its restriction to a convex subset of a cone is an ordinary convex function: on a segment the local supporting inequalities give convexity. This notion does not in general require an ambient convex extension. A rational homogeneous PL function is linear with rational coefficients on each cone of a finite rational refinement. All intersection degrees are computed with the convex-positive sign convention.

Let $Z$ be a pure $d$-dimensional rational weighted fan. Write $D_f C=f\cdot C$ for the ordinary tropical Cartier divisor of a rational homogeneous PL function $f$ on a subcycle $C$ of $Z$, and set
\[
 I_Z(f_1,\ldots,f_d)=\deg(D_{f_1}\cdots D_{f_d}[Z]),\qquad I_Z(f)=I_Z(f,\ldots,f).
\]
We allow signed divisors and signed intermediate cycles; thus $I_Z(f)$ is defined even when $f$ is not locally convex. We use the finite fan intersection calculus, in particular bilinearity, locality, commutation of Cartier divisors, and the fan projection formula (\cite[Propositions 3.7 and 4.8]{AR63}). Rational coefficients are handled by clearing denominators and multilinearity, and real cycle weights by linearity. On a one-dimensional balanced cycle $C$ with primitive rays $v_\rho$ and signed weights $w_C(\rho)$, the divisor formula at its vertex reads
\begin{equation}\label{eq:raypair63}
 \deg(D_g C)=\sum_{\rho}w_C(\rho)g(v_\rho).
\end{equation}
This signed identity is unchanged by adding a linear form, by balancing. Adding a linear form to any factor of an intersection product likewise leaves the degree unchanged. On a unit-weight linear $d$-plane the degree of a convex homogeneous PL function is $d!$ times the volume of its subgradient polytope in the dual lattice, with Lebesgue measure chosen so that a fundamental parallelepiped has volume one. This is the support-function form of the tropical hypersurface self-intersection formula (\cite[Proposition~2.15 and Theorem~4.3]{JY}); a constant plane weight multiplies the degree, and rational slopes follow by clearing denominators. All degrees in the local classification and complexity computations are finite Cartier degrees; no comparison with the analytic mass on a singular fan is required.

\begin{definition}\label{def:certificate}
A local obstruction certificate on $Z$ at the origin consists of a nonnegative locally convex rational homogeneous PL function $u$ and finitely many nonzero rational vectors $z_i\in Z$ satisfying
\begin{equation}\label{eq:obs}
  I_Z(u)>0,\qquad u(z_i)=0,\qquad
  \sum_i\lambda_i z_i=0\quad(\lambda_i\in\Q_{>0}).
\end{equation}
\end{definition}

\subsection{Projection and positivity}
The purpose of this subsection is to construct positive top degree without losing a chosen positive dependence, and to explain why such a dependence cannot give positive top degree on a regular model. We begin with the case where the dependence can be annihilated by a projection that retains full rank on at least one maximal cone. Section~\ref{sec:pointwise62} will treat the remaining case by a local perturbation. All arguments here use only Cartier divisors and elementary convex geometry.
\begin{proposition}\label{prop:projection63}
Let $Z$ be a positive balanced rational fan of dimension $d$ and let $\pi:E\to\R^d$ be an integral linear map with rank $d$ on some maximal span. Write $N_\sigma$ for the induced saturated lattice on a maximal span. Then for a generic $y\in\R^d$ outside the images of all lower-rank cones and proper faces,
\begin{equation}\label{eq:projectiondegree63}
 m_\pi=\sum_{\substack{\sigma\text{ maximal}\\ y\in\pi(\operatorname{relint}\sigma)\\ \rk(\pi|_{\Span\sigma})=d}} w_\sigma[\Z^d:\pi(N_\sigma)]>0
\end{equation}
is independent of $y$, and
\begin{equation}\label{eq:projectionmass63}
 I_Z\left(\sum_{j=1}^d |\pi_j|\right)=2^d d!\,m_\pi.
\end{equation}

\end{proposition}
\begin{proof}
By the fan push-forward construction and balancing, $\pi_*[Z]$ is a positive full-dimensional balanced cycle in $\R^d$. Such a cycle is a multiple of $[\R^d]$: adjacent top-dimensional cones have the same weight across every facet and a generic path crosses only facets, taking absent cones to have weight zero. The multiple is positive because some maximal cone maps with full rank. The local push-forward weights are exactly \eqref{eq:projectiondegree63}. On $\R^d$, the divisor of $|x_i|$ is twice the coordinate hyperplane; applying a distinct coordinate divisor restricts to another coordinate hyperplane with the same factor two, and a repeated coordinate divisor is zero. Hence the top degree of $\sum_i|x_i|$ is $d!2^d$. The fan projection formula applied $d$ times gives \eqref{eq:projectionmass63}. The push-forward here is the finite cycle push-forward of a linear map, not a claim of a proper push-forward of arbitrary Radon measures.
\end{proof}

\begin{lemma}\label{lem:projection}
Let $Z$ have dimension $k$. Suppose a positively dependent finite set $z_i\in Z\setminus\{0\}$ spans a rational subspace $W$, and some maximal cone $\sigma$ satisfies $W\cap\Span(\sigma)=0$. Then $Z$ admits a certificate. One may take $u=\sum_{j=1}^k|\pi_j|$ where $\pi:E\to\R^k$ is rational linear, annihilates $W$, and has rank $k$ on $\Span(\sigma)$.
\end{lemma}
\begin{proof}
Choose $\pi$ over $\Q$ by extending independent forms on the image of $\Span\sigma$ in $E/W$. Clear denominators to make $\pi$ integral. The function is nonnegative and ambient convex, and vanishes on the dependent directions. Proposition~\ref{prop:projection63} gives strictly positive degree.
\end{proof}
\begin{lemma}\label{prop:ambientcert}
Let $z_1,\ldots,z_s\in Z\setminus\{0\}$ be rational vectors admitting a strictly positive dependence, and put $W=\Span(z_1,\ldots,z_s)$. There exists a certificate with these prescribed zero directions whose potential is the restriction of a convex rational homogeneous PL function on $E$ if and only if
\begin{equation}\label{eq:ambientcriterion}
 W\cap\Span(\sigma)=0\qquad\text{for some maximal cone }\sigma\text{ of }Z.
\end{equation}
\end{lemma}
\begin{proof}
The sufficiency is Lemma~\ref{lem:projection}. For necessity, write the ambient convex homogeneous PL extension as $\max_{\ell\in A}\ell$, with $A$ a finite set of rational linear forms. Each $\ell\in A$ satisfies $\ell(z_i)\le0$ for every $i$. Pairing with the strictly positive relation gives $\ell(z_i)=0$ for all $i$. Thus every form in $A$ annihilates $W$, and the extension is pulled back from the rational quotient $p:E\to E/W$.

If \eqref{eq:ambientcriterion} fails, $p$ has rank less than $d$ on every maximal cone. The $d$-dimensional cycle push-forward $p_*[Z]$ is then zero: by definition only cones of full image dimension contribute. Apply the projection formula to the $d$ pulled-back Cartier divisors. Their top intersection has degree zero, since the push-forward on zero-cycles preserves degree (in particular the origin maps to the origin). This contradicts the positive degree of the certificate. Therefore \eqref{eq:ambientcriterion} holds.
\end{proof}

\begin{lemma}\label{lem:replace63}
Let $f,h$ be rational homogeneous PL functions on $Z$, with $g=h-f$. Their top-degree difference is
\begin{equation}\label{eq:replace63}
 I_Z(h)-I_Z(f)=\sum_{j=0}^{d-1}\deg\bigl(D_g D_h^jD_f^{d-1-j}[Z]\bigr).
\end{equation}
Every summand on the right is determined solely by the nonzero-ray germs of the cycles and functions in the open subset $\{g\ne0\}$ of $Z\setminus\{0\}$. In particular it is unchanged by replacing the initial weighted fan and the two functions by another pair that agrees, as weighted germs with the same lattice, throughout this subset, provided the new difference has no additional nonzero support.
\end{lemma}
\begin{proof}
The first formula is the telescoping factorization of commuting divisor operators. Refine so that all functions and one-dimensional mixed cycles in the formula are represented on common rational cones. Apply \eqref{eq:raypair63} to each one-dimensional cycle $D_h^jD_f^{d-1-j}[Z]$. Rays where $g$ is zero contribute nothing, including rays lying on the boundary of its nonzero set. The weight of any remaining ray is computed locally at a nonzero point of that ray by successive divisor operations, hence only from the indicated germs. Refinement invariance of the degrees gives the claim. No positivity or regularity assumption is needed in this argument.
\end{proof}

\begin{lemma}\label{lem:finiteorder}
If $h$ is locally convex and rational homogeneous PL, then $D_h C$ is effective for every positive balanced subcycle $C$ supported on $Z$. In particular $I_Z(h)\ge0$. If $f,h$ are such functions and $f\le h$, then $I_Z(f)\le I_Z(h)$.
\end{lemma}
\begin{proof}
Use a common refinement on which $h$ is linear on each cone. At a relative interior point of a facet of $C$, subtract a local affine lower support of $h$. The resulting function vanishes along the facet and has nonnegative inward normal slopes on the incident cones. The divisor weight is the sum of these slopes with the positive weights of $C$, by the usual balanced divisor formula. Thus every successive intersection with a locally convex PL function is effective. In \eqref{eq:replace63} the mixed one-dimensional cycles are therefore effective; pairing their weights with $g=h-f\ge0$ by \eqref{eq:raypair63} proves monotonicity. The same argument applies to effective balanced cycles with some zero weights, after removing their zero-weight maximal cones, and to mixed intersections of locally convex PL functions.
\end{proof}

\begin{remark}
\label{prop:weightcomparison}
On a fixed rational fan, changing the strictly positive balanced weights
does not change its obstruction certificates, including their prescribed
zero directions. Indeed, for two such weight systems $w,w'$, put
$a=\min_\sigma w'_\sigma/w_\sigma>0$ and
$b=\max_\sigma w'_\sigma/w_\sigma$. The difference cycles
$[\Sigma,w']-a[\Sigma,w]$ and $b[\Sigma,w]-[\Sigma,w']$ are effective
and balanced. Lemma~\ref{lem:finiteorder} and linearity in the initial
cycle give
\[
 0\le a I_w(u)\le I_{w'}(u)\le b I_w(u)
\]
for every locally convex rational homogeneous PL function $u$, where
$I_w(u)$ denotes its top degree with weights $w$. Thus positivity of
the degree is unchanged, and the other certificate conditions depend
only on the support and lattice. Different presentations of the same
rational support are handled by a common refinement.
\end{remark}

\begin{lemma}\label{lem:strictsupport}
For a locally convex rational homogeneous PL function $h$, let
\[
 C_Z(h)=\{\ell\in E^*: \ell\le h\text{ on }Z\}.
\]
A strict lower support at the vertex means a linear form $\ell$ with $\ell(z)<h(z)$ for all $z\in Z\setminus\{0\}$. Such a support exists if and only if $C_Z(h)$ has nonempty interior. If $\ell_0\in C_Z(h)$ is rational, a strict support exists if and only if the zero rays of $h-\ell_0$ on a PL refinement have no positive dependence. Moreover, a strict support always implies $I_Z(h)>0$.
\end{lemma}
\begin{proof}
Homogeneity makes every local affine support at the vertex a global linear lower support, so $C_Z(h)$ is a nonempty rational polyhedron and contains a rational point. Its inequalities are exactly the finitely many ray inequalities on a refinement where $h$ is linear. Strictness on those rays is equivalent to strictness on $Z\setminus\{0\}$, and to the existence of an interior point of this polyhedron. If zero rays of $h-\ell_0$ are positively dependent, any strict support gives a strictly negative pairing of their relation with $\ell-\ell_0$, which is impossible. Otherwise separation of zero from the convex hull of their primitive generators gives a rational linear form strictly negative on the zero rays. A sufficiently small positive multiple added to $\ell_0$ preserves all the other strict inequalities. The case of an empty zero set needs no perturbation.

Given a strict support, choose one rational and subtract it. The resulting function is bounded below by a positive multiple of any fixed norm on $Z$. Choose an integral projection $\pi$ having rank $d$ on one maximal cone. A sufficiently small positive rational multiple of $\sum_j|\pi_j|$ lies below the resulting function. Proposition~\ref{prop:projection63} and Lemma~\ref{lem:finiteorder} give strictly positive degree, which is unchanged by the subtraction of a linear form.
\end{proof}

\begin{lemma}\label{lem:product}
A certificate on $Z$ yields one on $Z\times\R^s$.
\end{lemma}
\begin{proof}
Use $\widetilde u(z,t)=u(z)+\sum_{j=1}^s|t_j|$ and the vectors $(z_i,0)$. By multilinearity and the product rule for Cartier divisors, its top degree is $2^s(d+s)!/d!$ times $I_Z(u)$, where $d=\dim Z$. Indeed each of the $s$ coordinate absolute-value factors must occur once and the remaining $d$ factors come from $Z$.
\end{proof}

\subsection{Lines and the one-dimensional case}
Regularity of a weighted fan is invariant under affine isomorphisms of its germ. For a positive-dimensional $Z$, a product $Z\times\R^s$ is regular if and only if $Z$ is regular: in a regular branching model the translation-invariant directions form the Euclidean factor, and quotienting by the given Euclidean factor leaves a regular model. In the linear case the quotient is a linear space. Quotient lattices are taken with their saturated sublattices.
\begin{lemma}\label{lem:line}
Let $Z$ be a positive balanced rational fan of pure dimension $d$. Its support lineality is the rational subspace
\begin{equation}\label{eq:lineality}
 \Lin(Z):=\{v:Z+\R v=Z\}=\bigcap_{\sigma\text{ maximal}}\Span(\sigma).
\end{equation}
The weighted cycle is translation invariant along this subspace. With its saturated lattice, $L=\Lin(Z)$ gives a weighted product decomposition $Z\cong L\times Z_0$, where $Z_0$ is a positive balanced rational fan with zero lineality. If a rational line in $Z$ is not contained in $L$, its opposite directions give a two-direction certificate by Lemma~\ref{lem:projection}.
\end{lemma}
\begin{proof}
A translation direction must lie in the span of each maximal cone, as is seen near its relative interior. For the reverse inclusion take a nonzero real vector $v$ in the common intersection and put $D=\R v$. Fix a maximal span $P$. Choose a generic interior point $y$ of a maximal cone in $P$ so that its image in $P/D$ avoids the projections of all faces contained in $P$ of codimension at least two, and all facet spans in $P$ containing $D$. These are finitely many proper subspaces. As $y+tv$ moves in either direction, it can exit a cone only through a facet $\tau$ with $D\not\subset\Span\tau$.

Every maximal cone incident to such a facet has span $\Span(\tau)+D=P$. Its projected primitive normal is therefore on one of the two opposite rays in the one-dimensional space $P/\Span\tau$. There is at most one incident maximal cone on each side, because two with the same side would overlap near the relative interior of the facet. Positive balancing forces a cone on the opposite side. Both cones have the same span $P$, so their primitive normals are opposite generators of the common rank-one quotient lattice $N_P/N_\tau$, where $N_P=N\cap P$ and $N_\tau=N\cap\Span\tau$. The balancing equation therefore forces their weights to be equal. Hence the line crosses the facet without leaving the support or changing the weight of the maximal cone it traverses. There are only finitely many such crossings. By density of the chosen generic points in the maximal cones and closedness of the support, $Z+D=Z$. The same argument at generic points proves invariance of the weighted cycle under translation by $D$. This proof applies to every real direction in the common intersection and establishes \eqref{eq:lineality}.

The intersection on the right is rational. Its lattice $N\cap L$ is saturated in $N$, so the quotient is free abelian and the exact sequence $0\to N\cap L\to N\to N/(N\cap L)\to0$ splits. Use such a lattice splitting to identify the ambient space with $L\times(E/L)$. The translation invariance already proved implies that the support is the inverse image of its quotient; it also ensures that the weights descend. More explicitly, the quotient support is a finite union of rational polyhedral cones, which admits a common fan refinement. Away from lower-dimensional faces, the quotient weight is the weight on its inverse image; translation invariance makes it well defined. Balancing descends in a product lattice splitting. The quotient has no remaining translation directions. Finally a line in the support outside $L$ fails to lie in some maximal span, so Lemma~\ref{lem:projection} applies to its opposite rational directions.
\end{proof}

A rational fan containing a real line contains a rational line: one of the rational cones $\sigma\cap(-\tau)$ contains a nonzero vector. After quotienting by $\Lin(Z)$, such a line, if it exists, is necessarily outside the remaining lineality space.
\begin{lemma}\label{lem:one}
A positive balanced one-dimensional fan that is not a generalized tropical line admits a certificate.
\end{lemma}
\begin{proof}
The primitive vectors $v_i$ have the strictly positive balancing relation $\sum_i w_i v_i=0$. If the relation space has dimension greater than one, first choose a strictly positive rational relation (by density in the rational kernel) and move in an independent rational relation direction, with a sign chosen so some coordinate decreases, until one coefficient becomes zero. Since the direction of motion is independent of the initial relation, the resulting nonnegative relation is nonzero. Let $I$ be its nonempty proper support, on which all its coefficients are positive. Take $h_i=0$ on $I$ and $h_i=1$ off $I$, and extend homogeneously. Zero is an affine support at the origin; elsewhere the function is linear. The degree $\sum_i w_i h_i$ is positive, giving a certificate.
\end{proof}

\subsection{Propagation and vanishing in a regular factor}
For a single regular model, \cite[Lemma~10.7]{APW} already establishes an ambient convex extension result. The following direct propagation argument is adapted to finite top degrees and also applies to regular factors inside products with nonregular fans.
\begin{lemma}\label{lem:propagate}
Let $h$ be continuous, locally convex and positively homogeneous on $Z$. Suppose $h(z_i)=0$ and $\sum_i\lambda_i z_i=0$ with $\lambda_i>0$. If $x\in Z$ satisfies $x+\R_{\ge0}z_i\subset Z$ for all $i$, then
\[
 h(x+t z_i)=h(x)\qquad(t\ge0,\ \text{all }i).
\]
\end{lemma}
\begin{proof}
The restriction $t\mapsto h(x+t z_i)$ is convex on $[0,\infty)$ by local affine support, and its ratio to $t$ tends to $h(z_i)=0$ by homogeneity and continuity. It is therefore nonincreasing. Let $\ell$ be the linear part of a common affine lower support of $h$ at $x$. The support inequality extends along each ray by convexity, giving $h(x)+t\ell(z_i)\le h(x+t z_i)\le h(x)$. Hence $\ell(z_i)\le0$ for all $i$. Pairing with the positive relation forces $\ell(z_i)=0$ for each $i$, proving the claim.
\end{proof}

\begin{lemma}\label{lem:zeroLine63}
If a nonnegative locally convex rational homogeneous PL function $h$ vanishes at $v$ and $-v$ for a nonzero rational $v\in\Lin(Z)$, then $I_Z(h)=0$.
\end{lemma}
\begin{proof}
The propagation lemma applies at every $x\in Z$ to $v,-v$. Thus $h$ descends through the quotient by the line $\R v$. The quotient has dimension $d-1$ by Lemma~\ref{lem:line}, and the top intersection of the pulled-back function vanishes by the product rule (or the projection formula).
\end{proof}

\begin{lemma}\label{lem:regularfactor}
Let $Z=S\times\Gamma\times Y$ be a positive product fan, with $S$ a real linear space, $\Gamma$ a generalized tropical line, and $Y$ a positive balanced rational fan (possibly a point). Suppose a nonnegative locally convex rational homogeneous PL function $h$ has a positively dependent rational zero configuration in $S\times\Gamma\times\{0\}$. Then $I_Z(h)=0$. The same conclusion holds if the configuration lies entirely in a Euclidean factor $S$ of any positive product fan.
\end{lemma}
\begin{proof}
Absorb the positive rational coefficients into the zero vectors. If all projections to $\Gamma$ vanish (or there is only a Euclidean factor), the configuration lies in $S$. Convexity and homogeneity on $S$ give subadditivity there. For any one nonzero zero vector $z$, the sum of the other vectors is $-z$, so $0\le h(-z)\le0$. Lemma~\ref{lem:zeroLine63} gives the conclusion.

Otherwise, the projected positive relation meets every ray of $\Gamma$, since that line has a unique relation up to scale. Group the original vectors by projected ray, assigning vectors with zero projection to any one group. On each convex page $S\times\R_{\ge0}v_j\times\{0\}$, subadditivity and nonnegativity show that the sum in the group is still a zero vector. We obtain vectors $z'_j=(b_j,\gamma_jv_j,0)$ with $\gamma_j>0$ and $\sum_j z'_j=0$. The unique relation among the projected vectors $\gamma_jv_j$ is their sum, so there is a rational linear map $B:\Span\Gamma\to S$ with $B(\gamma_jv_j)=b_j$ for each $j$.

From every point $(s,0,y)$ all the rays in directions $z'_j$ lie in $Z$. Lemma~\ref{lem:propagate} gives $h(s+B(t),t,y)=h(s,0,y)$ for all $t\in\Gamma$. Equivalently,
\[
 h(s,t,y)=h(s-B(t),0,y).
\]
Set $h_0(s,y)=h(s,0,y)$ and $p(s,t,y)=(s-B(t),y)$, so that $h=h_0\circ p$. Choose a positive integer $m$ clearing the denominators of $p$. Then $p_m=mp$ is integral and homogeneity gives $h=(h_0/m)\circ p_m$. Writing $d=\dim Z$, we have $(p_m)_*[Z]=0$ because $p_m(Z)\subset S\times Y$ and $\dim(S\times Y)=d-1$. The iterated finite projection formula gives
\[
 (p_m)_*\bigl(D_h^d[Z]\bigr)
 =D_{h_0/m}^d\bigl((p_m)_*[Z]\bigr)=0.
\]
The intersection $D_h^d[Z]$ is supported at the origin, where push-forward preserves its degree, so $I_Z(h)=0$. This argument needs no ambient convex extension and no mixed analytic calculus.
\end{proof}

\section{Pointwise classification and sharpness}\label{sec:pointwise62}
The only case not yet handled by the constructions of Section~\ref{sec:constructions} is a fan of dimension at least two with no line after quotienting by lineality. We intersect it with a codimension-$d-1$ linear space to obtain
a balanced collection of rays. The projection and single-cone
constructions show that the absence of a certificate forces a fixed ray
count. Moving the section across one suitable facet changes that count.
This contradiction is the geometric step that removes the genericity
assumption.

\subsection{Balanced sections and count rigidity}
A transverse one-dimensional section is a convenient way to extract a positive linear relation from the balancing of a higher-dimensional fan. Its Cartier intersection weights will be used only to guarantee positivity and to identify the rays; no choice of special initial weights is needed.

Let $Z$ be a finite positive balanced rational fan of pure dimension $d\ge2$, with a pointed simplicial presentation (subdivide if necessary). For a codimension-one connected component $Z'$ of its maximal cones, include all their faces and give the maximal cones their original weights. At every facet all incident maximal cones belong to the same component, so $Z'$ is itself balanced. Write $E'=\Span(Z')$, $n'=\dim E'$. Distinct components may meet in lower-dimensional faces; no pasting of potentials on those components is used below.

Call a rational linear subspace $H\subset E'$ of codimension $d-1$ transverse if it meets the span of every facet only at zero. Since each maximal cone has facets, this implies $\dim(H\cap\Span\sigma)=1$ for each maximal cone $\sigma$ of $Z'$. The nonzero intersection with the support is a disjoint union of open rays, each lying in the relative interior of a unique maximal cone. We write $s(H)$ for their number. The transverse condition is a nonempty open algebraic condition on the matrix of $d-1$ linear forms; it can be satisfied by rational forms.
\begin{lemma}\label{lem:slice62}
Let $H=\ker L$ be transverse, where $L=(\ell_1,\ldots,\ell_{d-1}):E'\to\R^{d-1}$ has integral coordinates. If $Z'\cap H\ne\{0\}$, its distinct primitive section rays $z_1,\ldots,z_s$ admit a strictly positive rational relation. More precisely, the positive one-dimensional Cartier intersection cycle
\[
 C_H=D_{|\ell_1|}\cdots D_{|\ell_{d-1}|}[Z']
\]
has precisely these rays, and the weight of a ray in $\operatorname{relint}\sigma$ is
\begin{equation}\label{eq:sectionweight}
 2^{d-1}w_\sigma[\Z^{d-1}:L(N_\sigma)].
\end{equation}
Here $N_\sigma$ is the saturated lattice in $\Span\sigma$.
\end{lemma}
\begin{proof}
Each absolute-value divisor is effective on a positive cycle by Lemma~\ref{lem:finiteorder} and has support in the corresponding kernel: off the kernel the function is locally linear. Consequently $C_H$ is effective and supported on $H\cap Z'$. Transversality to facet spans implies that every nonzero point of this intersection lies in the interior of a unique maximal cone, and that $L$ has rank $d-1$ on its span $P=\Span\sigma$.

We compute the local intersection along the corresponding section ray. At a nonzero point of the ray all the functions, and the initial cycle, agree locally with their restrictions to the weighted plane $P$. Split the saturated rank-one kernel lattice of $L|_{N_\sigma}$ off $N_\sigma$. In the quotient lattice the map induced by $L$ is an invertible real linear map with integral matrix, of index $[\Z^{d-1}:L(N_\sigma)]$. The $d-1$ distinct absolute-coordinate divisors on $\R^{d-1}$ have mixed degree $2^{d-1}$ by the coordinate calculation in Proposition~\ref{prop:projection63}. The finite projection formula on this quotient, followed by the product rule with the kernel line, gives \eqref{eq:sectionweight}. In particular every section ray has positive weight; no other ray is possible. These computations are local away from the vertex and do not require the equality of set-theoretic and stable intersections at the vertex.

Balancing of the one-dimensional cycle now gives a strictly positive relation among the primitive section vectors. Even if the initial weights are real, the relation kernel is rational, so its strictly positive part contains a rational point. Any rational transverse $H$ admits integral defining forms after clearing denominators. This proves the assertion using only the same finite divisor calculus as the obstruction constructions.
\end{proof}

The next construction addresses the case not covered by projection. Starting from a sum of $d-1$ absolute values, which has zero top degree, we add the missing slope inside a single maximal cone. The crucial point is to leave the chosen dependent section rays untouched. The exact degree formula is useful in its own right, but only positivity is needed for the classification.

\begin{lemma}\label{lem:raise62}
Let $H$ be transverse for $Z'$. Suppose a nonempty proper subset of its section rays admits a strictly positive dependence. Then $Z$ has a rational PL obstruction certificate at its vertex. No local regularity of the faces of $Z$ is required.
\end{lemma}
\begin{proof}
Choose a section ray outside the dependent subset and a rational $q$ on it, in the relative interior of a maximal cone $\sigma$. Extend rational defining forms $\ell_1,\ldots,\ell_{d-1}$ of $H$ to $E$ and set $f=\sum_{j=1}^{d-1}|\ell_j|$. On the nonzero boundary of $\sigma$, $f$ is strictly positive. Choose a rational form $a$ with $a(q)>0$ and a sufficiently small rational $\epsilon>0$ such that $f>\epsilon a$ on this boundary; the strict inequality follows by compactness of the unit link. Set
\[
 u(x)=\begin{cases}\max(f(x),\epsilon a(x)),&x\in\sigma,\\ f(x),&x\notin\sigma.\end{cases}
\]
This is nonnegative, rational homogeneous PL and locally convex: in the interior of $\sigma$ it is an ordinary convex function, near nonzero boundary points it equals $f$, and the zero form supports it at the origin. All rays of the chosen dependent subset lie outside $\sigma$ and remain zero directions.

\emph{Direct proof of positivity.} The repeated-factor argument gives $I_Z(f)=0$, since $D_{|\ell_j|}[Z]$ is supported on $\ker\ell_j$ and another application of the same divisor gives zero. Put $g=u-f\geq0$. By the telescoping identity of Lemma~\ref{lem:replace63} and the positivity of all mixed cycles from Lemma~\ref{lem:finiteorder},
\[
 I_Z(u)\geq \deg\bigl(D_g D_f^{d-1}[Z]\bigr).
\]
Moreover, $D_f^{d-1}[Z]=(d-1)!D_{|\ell_1|}\cdots D_{|\ell_{d-1}|}[Z]$. At the chosen section ray this effective one-dimensional cycle has a strictly positive weight, by the local lattice computation of Lemma~\ref{lem:slice62}. That computation applies to the whole fan, since a nonzero point in the relative interior of $\sigma$ has the same weighted germ in $Z$ as in $Z'$. Since $g(q)>0$, the ray pairing \eqref{eq:raypair63} gives strictly positive degree. This proves the obstruction without any exact volume formula.

\emph{Exact degree.} In fact the degree of this perturbation is exactly
\begin{equation}\label{eq:exactonecone63}
 I_Z(u)=w_\sigma 2^{d-1}(d-1)!\left|\det_{N_\sigma}(\ell_1|_P,\ldots,\ell_{d-1}|_P,\epsilon a|_P)\right|>0,
\end{equation}
where $P=\Span\sigma$ and the determinant is taken in a basis of $N_\sigma=N\cap P$. On the unweighted full plane $P$, put $F=f|_P$ and $U=\max(F,\epsilon a|_P)$. The open set $\{\epsilon a>F\}$ is convex, contains $q$, and avoids the boundary of $\sigma$. It is contained in $\operatorname{relint}\sigma$, since the segment from $q$ to any other point of that set could not cross the boundary. Consequently the difference $U-F$ has the same nonzero support and the same weighted germs as $u-f$ (with weight $w_\sigma$ on the plane). Lemma~\ref{lem:replace63} gives $I_Z(u)-I_Z(f)=w_\sigma(I_P(U)-I_P(F))$. The subgradient polytope of $U$ is the pyramid over the $(d-1)$-parallelotope $\sum_j[-\ell_j|_P,\ell_j|_P]$ with apex $\epsilon a|_P$. The apex lies outside the base span since $a(q)>0$. Its lattice Lebesgue volume, with a fundamental parallelepiped of the dual lattice having volume one, is $2^{d-1}|\det_{N_\sigma}(\ell_1|_P,\ldots,\ell_{d-1}|_P,\epsilon a|_P)|/d$. The plane intersection formula proves \eqref{eq:exactonecone63}, as desired.
\end{proof}
These two constructions now give a simple dichotomy. If a section is not a generalized tropical line spanning the entire section space, then either its span is too small or its positive relation is not unique. The following lemma handles these two cases, respectively.

\begin{lemma}\label{lem:count62}
For any nonempty transverse section of a codimension-one connected component $Z'$, at least one of the following holds:
\begin{enumerate}[label=\textup{(\roman*)}]
\item its section rays span $H$ and their relation space is one-dimensional, generated by a strictly positive relation;
\item a certificate on $Z$ is obtained by Lemma~\ref{lem:projection} or Lemma~\ref{lem:raise62}, using at most $n'-d+2$ zero directions.
\end{enumerate}
In particular, in the absence of certificates every such section satisfies
\begin{equation}\label{eq:count62}
 s(H)=n'-d+2.
\end{equation}
\end{lemma}
\begin{proof}
Let $W$ be the span of all section rays.\par\smallskip\noindent\emph{Case 1: rank defect.} If $W\subsetneq H$ and every maximal span of $Z'$ meets $W$ nontrivially, each such span has image of dimension $d-1$ in $E'/W$, since its intersection with $H$ is exactly one-dimensional. For two adjacent maximal cones the common facet has image of dimension $d-1$, since its span meets $H$ only at zero. The images of their maximal spans must coincide. By connectivity the images of all maximal spans coincide, contradicting $\dim(E'/W)\ge d$, because the maximal spans together span $E'$. Thus some maximal span is transverse to $W$. Lemma~\ref{lem:slice62} supplies a positive dependence, and Lemma~\ref{lem:projection} gives the second alternative. The zero configuration may be reduced to a minimal positive dependence without losing transversality.

\noindent\emph{Case 2: full span.} If $W=H$, the positive dependence implies $s\ge\dim H+1$. When equality holds, the relation space is one-dimensional and we have (i). Otherwise its dimension is at least two. Moving a strictly positive rational relation in an independent rational relation direction until a first coefficient becomes zero gives a nonzero nonnegative relation on a proper subset. Lemma~\ref{lem:raise62} gives the second alternative. In either construction a minimal positive dependence has at most $\dim H+1=n'-d+2$ directions, with rational positive coefficients. This proves the lemma and \eqref{eq:count62}.
\end{proof}

\subsection{Wall-crossing}
For the reader, the essential picture is a section passing through a facet of a fan. On one side of the wall it meets the maximal cones with positive normal sign, and on the other side it meets those with negative sign. Balancing guarantees that neither collection is empty, but does not require their cardinalities to be equal. We first illustrate this count in dimension two.

\paragraph{A two-dimensional example.}
Let $e_1,e_2,e_3$ be the standard basis of $\R^3$, put $e_4=-e_1-e_2-e_3$, and take the two-dimensional fan whose maximal cones are $\Cone(e_i,e_j)$ for $1\le i<j\le4$, with weight one. Here $\Cone$ denotes the nonnegative linear span. This is the standard tropical hyperplane fan (up to an overall change of sign). At the ray $\R_{\ge0}e_1$ the three projected inward normals are the images of $e_2,e_3,e_4$, whose sum is zero. The forms
\[
 \ell_t(x_1,x_2,x_3)=t x_1+2x_2+2x_3,
 \qquad H_t=\ker\ell_t
\]
have signs $(0,+,+,-)$ on $(e_1,e_2,e_3,e_4)$ at $t=0$. For rational $0<t\le1$ the signs become $(+,+,+,-)$, and $H_t$ meets the interiors of exactly the three cones with one generator $e_4$. For rational $-1\le t<0$ the signs are $(-,+,+,-)$, so it meets four cones: the pairs with one index in $\{1,4\}$ and one in $\{2,3\}$. In each case the section is transverse, and each pair of opposite signs gives exactly one ray. Thus crossing the wall at $t=0$ changes the ray count from four to three. At $t=-1$, the primitive section generators are
\[
 a=2e_1+e_2,\quad b=2e_1+e_3,\quad c=3e_2+2e_4,\quad h=3e_3+2e_4.
\]
The relation $3a+c+2h=0$ leaves out $b$, so Lemma~\ref{lem:raise62} can be applied with the cone $\Cone(e_1,e_3)$, preserving three dependent zero directions while raising the function along the ray generated by $b$. This example illustrates the local count, not the full line-free hypothesis in Lemma~\ref{lem:wall62}; the fan itself contains lines. The general argument below isolates a wall with unequal normal counts on an arbitrary line-free fan.

At a facet $\tau$ of $Z'$, the primitive inward normal rays of incident maximal cones in $E'/\Span\tau$ are distinct as rays: two cones with the same projected ray would overlap in a relative neighborhood of an interior point of $\tau$. Say a normal ray is paired if its opposite occurs among the incident normals. Pairing concerns directions, not equality of the weights.
\begin{lemma}\label{lem:unpaired62}
If $Z'$ contains no line, at some facet there is an unpaired inward normal ray.
\end{lemma}
\begin{proof}
Suppose all normals at all facets are paired. Fix the span $P$ of one maximal cone. Consider the union of the maximal cones with span $P$. Across every facet of such a cone, its opposite inward normal is supplied by another maximal cone in the same $P$, so the union contains both sides locally at the relative interior of each such facet. This finite union is closed in $P$. It must cover $P$: otherwise a generic polygonal path from a cone interior to an exterior point, avoiding the finite union of faces of codimension at least two and crossing facets transversely, would have a first exit through a facet, which is impossible. Hence $P\subset Z'$, contradicting the absence of lines.
\end{proof}

\begin{lemma}\label{lem:wall62}
Suppose $Z'$ is line-free. There are two nonempty rational transverse sections $H_+,H_-$ of codimension $d-1$ with different ray counts.
\end{lemma}
\begin{proof}
\emph{Step 1: unequal normal counts.} Choose a facet $\tau$ with an unpaired normal by Lemma~\ref{lem:unpaired62}; put $T=\Span\tau$. A generic linear functional on $E'/T$ assigns nonzero signs to all incident normals. There exists such a functional for which the numbers of positive and negative normals differ: cross the hyperplane in the dual annihilating an unpaired normal, at a point avoiding the hyperplanes of all other normals. Exactly one sign changes, so the difference in counts changes by two. This argument is valid because no other incident ray has the same or opposite direction as the unpaired ray. In quotient dimension one every positive balanced star is paired, so this case causes no exception. The balancing relation with strictly positive coefficients ensures both signs occur for either generic functional.

Lift a functional with unequal counts to a rational form $\ell_0$ annihilating $T$. Within the same open sign chamber choose it so it does not vanish identically on any maximal span or on any facet span distinct from $T$. This avoids only finitely many proper linear subspaces in the annihilator of $T$. Denote by $p$ and $m$ the positive and negative counts; $p,m>0$ and $p\ne m$.

\noindent\emph{Step 2: isolate one wall.} Choose a rational $q\in\operatorname{relint}\tau$ outside every facet span distinct from $T$. Such points exist since each intersection of $T$ with a distinct facet span is proper. Choose $d-2$ rational forms $a_1,\ldots,a_{d-2}$ annihilating $q$ so that their restrictions to $T$ have common kernel $\R q$, and so that the simultaneous kernel $H_0$ of these forms and $\ell_0$ has one-dimensional intersection with every maximal span and zero intersection with every facet span distinct from $T$. To check that the generic choices exist, for a maximal span $P$ the space $P\cap\ker\ell_0$ has dimension $d-1$. If it contains $q$, the $d-2$ forms can have rank $d-2$ on its quotient by $\R q$; otherwise their restrictions can be arbitrary. For a facet span $T'\ne T$, $T'\cap\ker\ell_0$ has dimension $d-2$ and does not contain $q$, so the restrictions can have rank $d-2$. For $T$ itself the same rank statement holds after quotient by $\R q$. Each required rank is an open nonempty polynomial condition on the common parameter space of forms annihilating $q$. Their finite intersection contains rational choices. For $d=2$ the list of $a_i$ is empty and these conditions have the same interpretation.

\noindent\emph{Step 3: cross the wall and count.} Take a rational form $b$ with $b(q)>0$ and define $H_\pm$ by the common kernel of the $a_i$ and $\ell_0\pm\varepsilon b$, for sufficiently small rational $\varepsilon>0$. These are transverse: on $T$ the last equation now removes the remaining line $\R q$; on all other facet spans the previous injectivity persists. The intersections with maximal spans are lines varying continuously. At $H_0$ the only boundary intersection ray in the fan is $\R_{\ge0}q$. In fact the other facet spans are avoided, and on facets with span $T$ the only possible directions are $\pm q$; $q$ is interior to $\tau$ and $-q$ is not in the fan. Thus counts in maximal cones not incident to $\tau$ are unchanged for small perturbations (use the closed unit links of those cones). For a maximal cone $\sigma$ incident to $\tau$, write $P=\Span\sigma$ and $K_0=\bigcap_i\ker a_i$ (take $K_0=E'$ when $d=2$). The space $P\cap K_0$ has dimension two: the $a_i$ have rank $d-2$ already on $T$, and $q\in P\cap K_0$. Choose a rational $v_\sigma\in P\cap K_0$ projecting to the inward normal half-line modulo $T$. Such a vector exists since $(P\cap K_0)\cap T=\R q$. Then $\ell_0(v_\sigma)\ne0$. For small signed $\delta$, the vector
\[
 x_\sigma(\delta)=q-\frac{\delta b(q)}{\ell_0(v_\sigma)+\delta b(v_\sigma)}v_\sigma
\]
spans $P\cap\ker(a_1,\ldots,a_{d-2},\ell_0+\delta b)$, is oriented towards $q$, and lies in $\operatorname{relint}\sigma$ precisely when the coefficient of $v_\sigma$ is positive. The denominator has the sign of $\ell_0(v_\sigma)$ for small $|\delta|$. The opposite oriented vector cannot enter the support because $-q\notin Z'$. Consequently $H_+$ cuts the $m$ cones with negative inward normal, whereas $H_-$ cuts the $p$ cones with positive inward normal. All other cuts agree. We obtain
\begin{equation}\label{eq:wall62}
 s(H_+)-s(H_-)=m-p\ne0.
\end{equation}
Both sections are nonempty by $m,p>0$.
\end{proof}

\Needspace{6\baselineskip}
\subsection{Proof of the classification}

\begin{proof}[Proof of Theorem~\ref{thm:pointwise62}]
Suppose first that $Z$ is nonregular. By Lemma~\ref{lem:line}, remove all its lineality at once: write $Z\cong L\times Z_0$ and let $d_0,n_0$ be the dimension and span dimension of $Z_0$. If the quotient has dimension zero, $Z$ is a linear space and hence regular, which is excluded. Otherwise the quotient is nonregular (a regular quotient would give a regular product), and $d_0\ge1$, $n_0-d_0=n-d$. A certificate on $Z_0$ lifts by Lemma~\ref{lem:product}, without increasing the number of zero directions.

\emph{Case 1: $d_0=1$.} Lemma~\ref{lem:one} gives a certificate.

\emph{Case 2: $d_0\ge2$ and $Z_0$ contains a line.} Take a rational one. Since $\Lin(Z_0)=0$, it fails to lie in some maximal span, giving a two-direction projection certificate.

\emph{Case 3: $d_0\ge2$ and $Z_0$ is line-free.} Choose any codimension-one connected component $Z'$ of $Z_0$. Lemma~\ref{lem:wall62} gives two nonempty transverse sections with different counts. At least one count differs from $n'-d_0+2$, so the first alternative in Lemma~\ref{lem:count62} is impossible for that section. Its second alternative gives a certificate on the whole quotient fan with at most $n'-d_0+2\le n_0-d_0+2$ zero directions. No pasting across components is needed.

In the one-dimensional construction, Carath\'eodory's theorem reduces the configuration to at most $n_0+1$ directions, with rational positive coefficients. The two-direction case also satisfies the bound. Lifting from the quotient proves (i)$\Rightarrow$(ii). Notice that this proof constructs a certificate of one of three types on the lineality-free quotient: a one-dimensional ray-value function, a full-rank projection potential, or a single-cone perturbation. The only lift used is addition of absolute coordinate values on the Euclidean factor. This explicit list will be used in the analytic proof.

Conversely, if $Z$ is regular then it is a linear space or $S\times\Gamma$ with $\Gamma$ a generalized tropical line. Lemma~\ref{lem:regularfactor}, with the remaining factor a point, shows that every nonnegative locally convex homogeneous PL function with a positively dependent zero configuration has top degree zero. This contradicts the certificate condition and proves (ii)$\Rightarrow$(i).
\end{proof}

\begin{corollary}\label{cor:strictcriterion}
A positive balanced rational fan is regular at its vertex if and only if, for every locally convex rational homogeneous PL function $h$ on it,
\[
 I_Z(h)>0\quad\Longleftrightarrow\quad h\text{ has a strict affine lower support at the vertex}.
\]
Equivalently, $I_Z(h)>0$ holds precisely when $C_Z(h)$ has nonempty interior, for every such $h$.
\end{corollary}
\begin{proof}
A strict support always gives positive degree by Lemma~\ref{lem:strictsupport}. Conversely suppose the fan is regular and $I_Z(h)>0$. If no strict support exists, subtract a rational lower support. Lemma~\ref{lem:strictsupport} yields a positive dependence among the zero rays of the resulting nonnegative function, with rational positive coefficients by rationality of the relation space. The degree is unchanged. This would be a certificate, contradicting Theorem~\ref{thm:pointwise62}. On a nonregular fan the theorem supplies a certificate, which has positive degree but cannot have a strict support. The final equivalence is Lemma~\ref{lem:strictsupport}.
\end{proof}

\subsection{Sharpness of the direction bound}\label{sec:complexity}
For a nonregular fan $Z$, let $\nu(Z)$ be the minimum number of distinct
zero directions in a local obstruction certificate. Set $\nu(Z)=+\infty$
when $Z$ is regular. Theorem~\ref{thm:pointwise62} gives
\[
 2\le\nu(Z)\le n-d+2
\]
in the nonregular case. We first record the simplest possible
configuration, then construct fans attaining the upper bound. The
invariant counts finite certificates; no lower bound for the support
of every nonsolvable measure is asserted.

\begin{remark}\label{thm:two63}
A two-direction certificate exists exactly when $Z$ contains a rational
line outside its lineality space. Indeed, two positively dependent
nonzero directions are opposite. If their line is in $\Lin(Z)$,
Lemma~\ref{lem:zeroLine63} forces degree zero. Otherwise
Lemma~\ref{lem:line} gives a maximal span not containing that line,
and Lemma~\ref{lem:projection} supplies the certificate. Thus this
condition is equivalent to $\nu(Z)=2$.
\end{remark}

\Needspace{10\baselineskip}
\begin{theorem}\label{thm:sharp63}
For every $d\ge1$ and every $n\ge d+1$ there is a positive integral-weighted rational $d$-fan spanning dimension $n$ for which
\begin{equation}\label{eq:sharpcomplexity63}
 \nu(Z)=n-d+2.
\end{equation}
Moreover, none of these extremal fans admits an ambient convex certificate. Thus the uniform bound of Theorem~\ref{thm:pointwise62} cannot be decreased, and ambient convex functions alone cannot prove the general classification.
\end{theorem}
\begin{proof}
Set $m=n-d+1\ge2$, and let $T=\R^m$ with its standard lattice. Start with the $m+1$ simplex directions
\[
 e_1,\ldots,e_m,\qquad v_0=-\sum_{i=1}^m e_i.
\]
Choose an additional rational ray whose primitive generator $w$ avoids the spans of every $m-1$ of these vectors. Such a choice is possible because a finite union of proper rational subspaces does not cover $T$. Any $m$ distinct vectors in the resulting collection are linearly independent. They admit strictly positive rational balancing weights: writing $w=\sum_i b_i e_i$, give $e_i$ weight $1-\epsilon b_i$, give $v_0$ weight $1$, and give $w$ weight $\epsilon$, where $\epsilon>0$ is rational and sufficiently small. Clear denominators to obtain positive integer weights, and denote the resulting balanced curve fan by $\Gamma$. Its relation space has dimension two, so $\Gamma$ is not a generalized tropical line. Moreover, its smallest positive dependence has exactly $m+1$ rays: every set of at most $m$ rays is linearly independent, while $e_1+\cdots+e_m+v_0=0$.

Put $S=\R^{d-1}$ and $Z=S\times\Gamma$, with the product lattice and weights. This fan has dimension $d$ and spans the $n$-dimensional space $S\oplus T$. Define a homogeneous PL function $h$ on $\Gamma$ by setting its values to zero on the original simplex generators and to one on $w$. As in Lemma~\ref{lem:one}, this function is nonnegative and locally convex, and its degree is the positive weight of the ray generated by $w$. Lemma~\ref{lem:product} therefore gives a certificate on $Z$, explicitly with potential
\[
 u(s,t)=\sum_{j=1}^{d-1}|s_j|+h(t),
\]
and with the $m+1$ zero directions $(0,e_1),\ldots,(0,e_m),(0,v_0)$. Thus $\nu(Z)\le m+1$.

For the reverse inequality, let $z_1,\ldots,z_r$ be the zero directions of any certificate on $Z$, with a strictly positive relation. If their projections to $T$ all vanish, the configuration lies in $S$, so Lemma~\ref{lem:regularfactor} forces the top degree to vanish, a contradiction. Otherwise, project the relation to $T$, discard zero projections, and group the remaining terms along the rays of $\Gamma$. The resulting relation is strictly positive on the set of rays that occur. That set has at least $m+1$ members by the independence property above. Since each original direction projects to at most one ray, $r\ge m+1$. This proves \eqref{eq:sharpcomplexity63}.

Finally, consider any positively dependent nonzero directions in $Z$, and let $W$ be their span. Every maximal span of $Z$ has the form $S\oplus\R v$, where $v$ generates a ray of $\Gamma$. If $W\cap S\ne\{0\}$, then $W$ meets all these maximal spans nontrivially. Suppose instead that $W\cap S=\{0\}$. The projection of $W$ to $T$ is then injective and nonzero. The projected positive relation, grouped as above, uses at least $m+1$ distinct rays, any $m$ of which span $T$. Thus the projection is also surjective, and $W$ is the graph of a linear map $B:T\to S$. For every ray generator $v$ of $\Gamma$, the nonzero vector $(B(v),v)$ belongs both to $W$ and to $S\oplus\R v$. Consequently $W$ again meets every maximal span nontrivially. Lemma~\ref{prop:ambientcert} rules out an ambient convex certificate in both cases.
\end{proof}

\section{Global nonsolvability and smooth data}\label{sec:global}
We now work in the analytic setting of \cite{APW}. The necessity proof proceeds in three steps: realize a certificate by a global potential with positive mass at the center; force contact at the center using finitely many constraints; and use the resulting mass deficit to rule out solutions. The first step is proved by moving atoms on flat charts. In particular, the argument does not require an identification of the top Chow degree with the analytic mass of a general PL potential on a singular fan.

\subsection{Analytic inputs and realization}
We work throughout this section under the hypotheses of Theorem~\ref{thm:main}, including the rational simplicial polyhedral structure convention of \cite[Section~2.1.3]{APW}. In particular the local charts at points of $X_o$ have positive integer weights. A flat chart means an open subset of an ordinary weighted affine $d$-plane. We write $g$ for a local potential of $\omega$, so that $g+\varphi$ is the local total potential of $\varphi\in\CPSH_\omega(X)$. The following list collects the analytic results used below and makes explicit their roles in the obstruction argument.
\begin{enumerate}[label=\textup{(A\arabic*)}]
\item\label{A1} \emph{Measures and continuity.} We use nonnegativity and weak continuity of the global operator $\MA_\omega$ under uniform convergence of global continuous $\omega$-psh potentials (\cite[Theorem~6.2(1)]{APW}). We also use its locality on $X_o$ for global potentials that agree on an open set and invariance under addition of constants. Both are consequences of the regularization and differential formulas; a proof is given immediately below. On a flat affine chart, if the total potential $\varphi+g$ is smooth, its measure is a fixed positive chart normalization times the ordinary Hessian determinant measure, including the constant chart weight (\cite[Theorem~6.2(2), Remark~8.2]{APW}). We will deduce the flat formula for nonsmooth total potentials below using only global weak continuity.
\item\label{A2} \emph{Local realization.} For any local $f\in\LConv$ near $x\in X_o$, strong semipositivity yields $\psi\in\CPSH_\omega(X)$, a constant $C>0$, and an affine function $a$ with $\psi+g=Cf+a$ near $x$, where $g$ is a local potential for $\omega$ (\cite[Definition~5.16]{APW}).
\item\label{A3} \emph{Envelopes.} For a nonempty compact $K\subset X_o$ and $c\in C(K)$, write $f=c$ on $K$ and $f=+\infty$ off $K$. The envelope is
\[
 P_\omega(f)=\left(\sup\{v\in\PSH_\omega(X): v\le f\}\right)^*,
\]
where $*$ is upper semicontinuous regularization. It belongs to $\CPSH_\omega(X)$ by \cite[Corollary~4.17]{APW}, since $f$ is bounded below and finite somewhere in $X_o$. It respects the constraint on $K$: by \cite[Theorem~4.14]{APW} the admissible potentials have a uniform Lipschitz bound on compact interior chart neighborhoods, so upper semicontinuous regularization does not change their supremum on $X_o$. The case of a finite set is \cite[Example~4.19]{APW}.
\item\label{A4} \emph{Total mass.} All continuous global $\omega$-psh functions have Monge--Amp\`ere mass $V_\omega$ and no boundary mass (\cite[Corollary~6.5, Theorem~6.6]{APW}).
\end{enumerate}
We also use uniqueness from \cite[Theorem~8.1]{APW} and existence in the
regular case $\mathcal R=X_o$ from \cite[Theorem~10.4]{APW}. In particular,
$V_\omega>0$ by \cite[Remark~8.2]{APW}. The results stated in \cite{APW} are our direct analytic inputs. Their
mixed differential foundations are developed in the companion work
\cite{APWcalc} and summarized in Section~2 of \cite{APW}. The mass-transfer argument below uses
measures of global potentials for the fixed form $\omega$; the preliminary
proof of locality uses regularization with varying reference forms.
A separate local operator on a singular fan, or scaling and affine
invariance of such an operator, is not needed.

\paragraph{Locality and invariance under constants.}
For completeness we derive these two properties from \cite[Theorems~5.13 and 6.2]{APW}, rather than using them implicitly in contact comparison. Fix a K\"ahler form $\theta$ and positive $\epsilon_j\downarrow0$. The reference forms $\omega_j=\omega+\epsilon_j\theta$ are K\"ahler: a sum of a locally convex and a strictly locally convex local potential is strictly locally convex. If $u,v\in\CPSH_\omega(X)$, they are also $\omega_j$-psh. For each $j$, apply \cite[Theorem~5.13(1)]{APW} with reference form $\omega_j$ to choose $\omega_j$-psh, $\omega_j$-PL functions $u_j,v_j$ satisfying
\[
 \|u_j-u\|_{C(X)}+\|v_j-v\|_{C(X)}<1/j.
\]
Choosing a common reference form before approximating is important: both total potentials are PL in the same local reference, and their maximum is again PL on a common refinement. The local formula in \cite[Theorem~6.2(2)]{APW} gives locality and constant-shift invariance for these PL potentials. Weak continuity with varying reference form (part (1) of that theorem) proves invariance under constants for all continuous potentials.

Suppose now that $u=v$ on an open set $U\subset X_o$. Put
\[
 w_j=\max(u_j+2/j,v_j),\qquad \widetilde w_j=\max(u_j,v_j+2/j).
\]
Both are $\omega_j$-psh and $\omega_j$-PL, and converge uniformly on $X$ to $\max(u,v)$. On $U$ they equal $u_j+2/j$ and $v_j+2/j$ respectively. Thus their measures restrict on $U$ to $\MA_{\omega_j}(u_j)$ and $\MA_{\omega_j}(v_j)$, respectively, by the PL differential formula. Testing against continuous functions with compact support in $U$ and using Theorem~6.2(1) of \cite{APW} gives
\[
 \MA_\omega(u)|_U=\MA_\omega(\max(u,v))|_U=\MA_\omega(v)|_U.
\]
This proves the two properties needed in (A1); no assertion about the normalization at a singular point is used.

\paragraph{Flat masses and a uniform realization.}
In ordinary convex analysis an atom at a point is measured by the volume of the subgradient at that point. We first recover this formula on a flat chart from the APW global operator. Then we show that a convergent family of local potentials can be realized with a common scale and on a common neighborhood. This uniformity is what allows the positive mass to survive as a flat point tends to the prescribed singular point.

\begin{lemma}\label{lem:flatglobal}
Let $\varphi\in\CPSH_\omega(X)$ and let $B$ be a flat $d$-dimensional affine chart of constant positive weight in $X_o$, with local reference potential $g$. Then on $B$ the global measure $\MA_\omega(\varphi)$ equals the ordinary Alexandrov measure of the locally convex function $H=\varphi+g$ (computed on convex coordinate neighborhoods), multiplied by the positive chart normalization in (A1). In particular at a PL vertex $p\in B$ its mass is that normalization times the dual-lattice volume of $\partial H(p)$.
\end{lemma}
\begin{proof}
Fix a point $p\in B$ and center flat coordinates at $p$. By (A2), on a small ball about $p$ a global potential $\chi$ has total potential $\chi+g=\lambda\|z\|^2+a(z)$, with $\lambda>0$ and $a$ affine. Choose $r>0$ with the closed ball of radius $2r$ contained in this neighborhood. The function $H$ is ordinarily convex there. Choose $0<\delta_j<1$ tending to zero and smooth convex convolutions $H_j$ on the ball of radius $r$, with
\[
 \|H_j-H\|_{C(\overline B_r)}\le\delta_j\lambda r^2/16.
\]
This follows from uniform continuity on the larger compact ball and convolution by a sufficiently small nonnegative mollifier. Set $\varphi_j^0=(1-\delta_j)\varphi+\delta_j\chi$ and
\[
 G_j=(1-\delta_j)H_j+\delta_j a+\delta_j\lambda\bigl(\tfrac12\|z\|^2+\tfrac14 r^2\bigr).
\]
On $B_r$, replace $\varphi_j^0$ by $\max\{\varphi_j^0,G_j-g\}$ and keep it elsewhere, obtaining a global potential $\varphi_j$. Indeed,
\[
 G_j-(\varphi_j^0+g)=(1-\delta_j)(H_j-H)+\delta_j\lambda(r^2/4-\|z\|^2/2).
\]
This difference is strictly negative on a fixed collar of $\partial B_r$, and strictly positive on $B_{r/4}$, by the error bound. The local maximum construction (\cite[Lemma~4.13]{APW}) gives $\varphi_j\in\CPSH_\omega(X)$. Both the change on the ball and $\varphi_j^0-\varphi$ tend uniformly to zero on their domains. Thus $\varphi_j\to\varphi$ uniformly on $X$, and $\varphi_j+g=G_j$ on the fixed inner ball. By (A1), the restriction of $\MA_\omega(\varphi_j)$ there is the normalized ordinary smooth Monge--Amp\`ere measure of $G_j$. The convex functions $G_j$ converge uniformly to $H$ there; classical Alexandrov weak continuity (\cite[Lemma~1.2.3]{Gutierrez}) identifies the limit on compactly supported tests. Global weak continuity identifies the same limit with $\MA_\omega(\varphi)$. This proves the formula near $p$, hence throughout $B$. Only ordinary convex geometry on a flat chart is used.
\end{proof}

\begin{lemma}\label{lem:globalrealization}
In a chart centered at $x\in X_o$, suppose $f_j,f$ are continuous locally convex functions on a common neighborhood with $f_j\to f$ locally uniformly. Given any smaller chart neighborhood of $x$, there exist a fixed ball $B_{r/4}$ contained in it, a constant $b>0$, an affine function $a$, a constant $c$, and global potentials $\psi_j,\psi\in\CPSH_\omega(X)$ such that
\[
 \psi_j+g=a+c+b f_j,\qquad \psi+g=a+c+b f
 \quad\text{on }B_{r/4},\qquad \psi_j\longrightarrow\psi\text{ uniformly on }X.
\]
The same conclusion holds for a family indexed by $t\downarrow0$.
\end{lemma}
\begin{proof}
Choose $\psi_0$ by (A2) applied to the squared ambient norm, so that $\psi_0+g=\lambda\|z\|^2+a(z)$, $\lambda>0$, on a neighborhood of zero. Take a closed chart ball $\overline B_r$ contained in the common domain, the quadratic realization neighborhood, and the prescribed neighborhood. Choose $M\ge1$ bounding $|f_j|$ and $|f|$ on the ball; uniform convergence gives such a bound, enlarging it to cover finitely many initial terms if needed. For a parameter family use all sufficiently small parameters. Set $c=\lambda r^2/4$ and choose $b>0$ so that $bM<c/2$. On the ball put
\[
 \psi_j=\max\{\psi_0,a+c+b f_j-g\},
\]
and keep $\psi_0$ elsewhere; define $\psi$ with $f$ in place of $f_j$. These definitions glue, since $c+bM<3\lambda r^2/8$ forces the first entry to dominate on a fixed collar. For $\|z\|<r/4$ the second entry strictly dominates, since $c-bM>\lambda r^2/8$. Both are locally convex total potentials, so the gluing gives global continuous $\omega$-psh potentials by \cite[Lemma~4.13]{APW}. Finally $\|\psi_j-\psi\|_{C(X)}\le b\|f_j-f\|_{C(\overline B_r)}$. No measure identity is used in this construction.
\end{proof}

\begin{proposition}\label{prop:movingmass}
Let $x\in X_o$ be nonregular, with tangent fan $Z_x$ of dimension $d$ and span dimension $n_x$. In every chart neighborhood of $x$ there is a smaller chart ball, a certificate $u$ of Theorem~\ref{thm:pointwise62} on $Z_x$ with at most $n_x-d+2$ distinct zero directions, and a global $\psi\in\CPSH_\omega(X)$ such that on that ball
\begin{equation}\label{eq:global-atom-realization}
 \psi+g=b u+a',\qquad b>0,\quad a'\text{ affine},\qquad
 \MA_\omega(\psi)(\{x\})>0.
\end{equation}
Moreover every prescribed ambient convex zero configuration of a certificate can be retained in such a realization, after replacing its potential by a projection potential.
\end{proposition}
\begin{proof}
We use the moving-atom argument of \cite[Lemma~8.5]{APW}, adapted to the explicit zero configurations and performed on $X$ itself. In each case we construct locally convex $u_t$ converging locally uniformly to a finite certificate $u$ on the tangent fan. There is a flat point $x_t$ of the original $d$-dimensional fan tending to its vertex, where the ordinary subgradient of $u_t$ in the flat chart has fixed strictly positive $d$-dimensional volume. The weight of that chart is fixed as well.

First, for a prescribed ambient convex certificate on the original fan, Lemma~\ref{prop:ambientcert} supplies an integral map $\pi:E\to\R^d$ annihilating its zero directions and having full rank on some maximal span. Choose $q$ in the relative interior of that cone. The functions
\[
 u_t(z)=\sum_{j=1}^d |\pi_j(z)-t\pi_j(q)|
\]
tend locally uniformly to the projection certificate, retaining its original zero configuration at the limit. At $tq$ the ordinary subgradient is the full-dimensional parallelotope of the $d$ independent restricted forms with both signs; it is independent of $t$.

For the general existence assertion, use the constructions in the proof of Theorem~\ref{thm:pointwise62}. Work first on the lineality-free quotient of dimension $d_0$. If its certificate comes from a rank-preserving projection, the preceding construction applies with $d_0$ in place of $d$. In the single-cone case of Lemma~\ref{lem:raise62}, use its notation $f=\sum_j|\ell_j|$, $q\in\operatorname{relint}\sigma$ and $a(q)>0$. On $\sigma$ put $u_t=\max(f,\epsilon a-t\epsilon a(q))$, and use $f$ outside $\sigma$. These functions agree with $f$ near the nonzero boundary, and, for $t>0$, also near the origin. Thus they are locally convex everywhere. Their uniform error relative to the homogeneous limit is at most $t\epsilon a(q)$. At $tq$ both entries vanish; their ordinary subgradient on the maximal span is the full-dimensional pyramid of \eqref{eq:exactonecone63}. In particular its volume is independent of $t$ and positive. In dimension one, for the certificate of Lemma~\ref{lem:one}, choose a primitive ray generator $q$ with $u(q)=1$ and take $u_t=\max(u-t,0)$ on the curve fan. At $tq$ on its open ray the slope jump is one.

If the original fan has a lineality factor of dimension $s$, lift these quotient functions by adding $\sum_{i=1}^s |y_i|$ in product lattice coordinates as in Lemma~\ref{lem:product}. At $(tq,0)$ the chart of the original fan is flat of dimension $d_0+s=d$ and of fixed positive weight. Its ordinary subgradient is the product of the previous body and the $s$-cube. The functions converge locally uniformly to the lifted certificate. No analytic product identity on singular fans is used. In all constructions let $P$ denote the resulting fixed full-dimensional subgradient body in the chosen original maximal span; thus $\operatorname{vol}(P)>0$.

Apply Lemma~\ref{lem:globalrealization} to this family on the original chart of $X$ at $x$, identifying its origin with $x$. It produces global potentials $\psi_t\to\psi$ uniformly, with $\psi_t+g=a+c+bu_t$ on a fixed inner ball. The flat points $x_t$ belong to that ball for all sufficiently small $t$. At each such point Lemma~\ref{lem:flatglobal} gives
\begin{equation}\label{eq:uniform-global-mass}
 \MA_\omega(\psi_t)(\{x_t\})=c_\sigma b^d\operatorname{vol}(P)=:m_0>0,
\end{equation}
where $c_\sigma$ is the fixed positive normalization for the weighted flat chart. The factor $b^d$ here is just ordinary subgradient-volume scaling on that flat $d$-plane. By global weak continuity in (A1), $\MA_\omega(\psi_t)\rightharpoonup\MA_\omega(\psi)$. On any sufficiently small closed chart ball $K$ containing $x$ in its interior, $x_t\in K$ eventually. Positivity and the closed-set inequality for weak convergence give $\MA_\omega(\psi)(K)\ge m_0$. Shrinking a nested sequence of such compact balls to $x$ gives $\MA_\omega(\psi)(\{x\})\ge m_0$. The limit also has the total potential $a+c+bu$ on the inner ball. This proves \eqref{eq:global-atom-realization} with $a'=a+c$.

The number of zero directions is that of the finite construction. Positively proportional zero vectors can be merged by rescaling their coefficients. The approximating functions need not have the zero configuration: only their limiting certificate must have it. This proves the claimed bound and the statement for ambient certificates.
\end{proof}

\paragraph{Scope of the analytic transfer.}
The proposition realizes the explicit certificates of the classification,
and also every prescribed ambient convex zero configuration by a projection
potential. It gives the bound $n-d+2$ used in the global theorem. It does
not identify the analytic mass of an arbitrary singular PL potential with
its Cartier degree. The finite sharpness theorem therefore makes no claim
of a minimum support size among all nonsolvable measures.

\subsection{Finite constraints and nonsolvable data}
The preceding construction yields a potential with positive mass at a nonregular center. To turn this fact into nonsolvability we impose upper constraints only at nearby zero directions. A positive dependence makes the central constraint automatic, even if the convex hull of the constrained points is not contained in the fan. The envelope therefore retains positive mass at the center. Ordered contact comparison then rules out measures whose atoms at the constrained points demand more mass than the envelope supplies.

\begin{lemma}\label{lem:contactset}
This global form of contact comparison includes the single-point comparison used in \cite[Lemma~9.4]{APW}. If $u,v\in\CPSH_\omega(X)$ satisfy $u\le v$, and $C=\{u=v\}$, then
\[
 \MA_\omega(u)|_C\le \MA_\omega(v)|_C.
\]
\end{lemma}
\begin{proof}
For $\delta>0$, let $v_\delta=\max(v,u+\delta)$. This is a continuous $\omega$-psh potential converging uniformly to $v$. On the open set $\{u+\delta>v\}$, which contains $C$, locality and invariance under addition of constants in (A1) give equality of the measures of $v_\delta$ and $u$ on $X_o$ within that set. Neither measure charges the boundary by (A4). Consequently for any nonnegative continuous test function $f$ on $X$,
\[
 \int_C f\,d\MA_\omega(u)\le\int_X f\,d\MA_\omega(v_\delta).
\]
Let $\delta\downarrow0$ by (A1), then restrict the resulting measure inequality to $C$.
\end{proof}

\begin{lemma}\label{lem:redundancy}
Let $p_1,\ldots,p_N\in Z\setminus\{0\}$ and suppose
\[
 \lambda_i\ge0,\qquad \sum_i\lambda_i=1,
 \qquad \sum_i\lambda_i p_i=0.
\]
If $v$ is locally convex on a neighborhood of zero containing the radial
segments $[0,p_i]$, then
\[
 v(0)\le\sum_i\lambda_i v(p_i).
\]
In particular, constraints $v(p_i)\le0$ force $v(0)\le0$.
\end{lemma}
\begin{proof}
Take a local affine lower support $a$ of $v$ at zero. Convexity along
each radial segment extends $v\ge a$ to its endpoint. Consequently
\[
 v(0)=a(0)=\sum_i\lambda_i a(p_i)
 \le\sum_i\lambda_i v(p_i).
\]
Only the radial segments, not their convex hull, need lie in the fan.
\end{proof}

\begin{proposition}\label{prop:global}
Let $y\in X_o$ and suppose a homogeneous locally convex PL certificate $u$ on $Z_y$ has $s$ distinct zero directions $z_1,\ldots,z_s$ with strictly positive relation coefficients. Suppose $u$ is realized by a global potential $\psi$ on a chart ball about $y$ as in \eqref{eq:global-atom-realization}, with $m=\MA_\omega(\psi)(\{y\})>0$. Choose arbitrary sufficiently small positive radii $t_i$, put $p_i=t_i z_i$ in the chart, and set $S=\{p_1,\ldots,p_s\}$ and $c_{p_i}=\psi(p_i)$. Define $f_S(p)=c_p$ for $p\in S$ and $f_S=+\infty$ on $X\setminus S$; $P_\omega(f_S)$ denotes the envelope in (A3). Then $F=P_\omega(f_S)$ satisfies
\[
 F(y)=\psi(y),\qquad \MA_\omega(F)(\{y\})\ge m,
 \qquad V_\omega-\MA_\omega(F)(S)\ge m.
\]
Here $m$ is independent of the radii. No additional points on a subdivision are needed.
\end{proposition}
\begin{proof}
By (A3), $F\ge\psi$ and $F(p_i)\le\psi(p_i)$. On the realization ball the function $v=(F+g-a')/b$ is locally convex and satisfies $v(p_i)\le u(p_i)=0$. Dividing the positive relation coefficients of the $z_i$ by $t_i$ and normalizing gives a positive barycentric relation among the $p_i$. Lemma~\ref{lem:redundancy} implies $F(y)\le\psi(y)$, so the two global potentials touch at $y$. Lemma~\ref{lem:contactset} applied to $\psi\le F$ yields $\MA_\omega(F)(\{y\})\ge m$. Since $y\notin S$, positivity and (A4) give the mass deficit on $S$. No analytic scaling at the singular center and no interpolation on truncated cones are required.
\end{proof}

\begin{proposition}\label{prop:measures}
Let $F=P_\omega(f_S)$ and suppose $\nu=\MA_\omega(F)$ satisfies $\nu(S)<V_\omega$. Then every measure $\mu$ of the form \eqref{eq:family}, with $b_i=\nu(\{p_i\})$, is unsolvable.
\end{proposition}
\begin{proof}
Suppose $\varphi$ solves \eqref{eq:ma}. Normalize it by a constant so that $\max_{p\in S}(\varphi(p)-F(p))=0$. Then $\varphi\leq F\leq f_S$ on $S$, hence $\varphi\leq F$ everywhere by the envelope definition. There is $p\in S$ where equality holds. Apply Lemma~\ref{lem:contactset} directly to the two ordered global potentials. It gives $\mu(\{p\})\leq\nu(\{p\})$, contrary to $a_i>b_i$. The open simplex is nonempty since $\Delta=V_\omega-\nu(S)>0$: take $a_i=b_i+\Delta t_i$ with $t_i>0$, $\sum_i t_i=1$. This is the contact comparison argument from the proof of \cite[Theorem 9.2]{APW}, now applied to the localized envelope of Proposition~\ref{prop:global}.
\end{proof}

\begin{corollary}\label{cor:regularatoms}
Let $x\in X_o\setminus\mathcal R$ and let $U\subset X_o$ be an open neighborhood. Put $V=V_\omega$. There is an integer $s\le n_x-d+2$ with the following property. There are pairwise disjoint relatively compact open sets $O_1,\ldots,O_s$ in top-dimensional affine chart interiors in $U$, and a nonempty relatively open set $A$ in the positive mass simplex $\{a_i>0,\ \sum_i a_i=V\}$, such that
\[
 \sum_{i=1}^s a_i\delta_{q_i}\text{ has no continuous solution}
 \quad(q_i\in O_i,\ (a_i)\in A)
\]
with all the $O_i$ contained in a fixed compact $K\subset U$. If $n_x-d\le e$ at every point of $X_o$ for a fixed nonnegative integer $e$, universal solvability is equivalent to solvability for all positive atomic measures of mass $V$ supported on at most $e+2$ points in top-dimensional affine chart interiors.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:movingmass} at the prescribed point $x$ and choose its chart ball inside $U$. Propositions~\ref{prop:global} and \ref{prop:measures} then give points $p_i$, bounds $c_i$ and the envelope $F=P_\omega(f_S)$, with $b_i=\MA_\omega(F)(\{p_i\})$ and $\sum_i b_i<V$. Choose a positive mass vector $a^*$ with $a_i^*>b_i$. Fix pairwise disjoint compact chart neighborhoods $K_i\subset U$ of $p_i$ and put $K=\bigcup_i K_i$. Let $q_i\in K_i$ approach $p_i$ and let $F_q$ be the envelope with bounds $c_i$ at $q_i$. The finite envelope property (A3) ensures these potentials are continuous and admissible at their constraint points.

We first establish a uniform estimate for moving constraints. By \cite[Theorem 4.14]{APW}, all global $\omega$-psh potentials have a common Lipschitz constant $L_i$ on $K_i$ in the chart metric $d_i$. Thus $F_q(p_i)\le c_i+L_i d_i(p_i,q_i)$. Subtracting $\delta=\max_i L_i d_i(p_i,q_i)$ from $F_q$ gives an admissible competitor for $F$. Conversely $F-\delta$ is admissible for $F_q$. Therefore
\begin{equation}\label{eq:moving-envelope}
 \|F_q-F\|_{C(X)}\le \max_i L_i d_i(p_i,q_i).
\end{equation}
The same argument with bounds $c_i'$ at $q_i$ replaces the right-hand side by $\max_i(|c_i'-c_i|+L_i d_i(p_i,q_i))$. In particular, global weak continuity of Monge--Amp\`ere measures gives
\begin{equation}\label{eq:moving-atom}
 \limsup_{q\to p}\MA_\omega(F_q)(\{q_i\})\le b_i.
\end{equation}
Indeed, for a closed chart ball about $p_i$ contained in $X_o$, the moving point is eventually in the ball; apply weak convergence on the chart to that compact set and then shrink the ball to $p_i$. No continuity of individual atomic masses is assumed.

Choose $\eta>0$ with $a_i^*>b_i+3\eta$ for all $i$. For every sufficiently close tuple $q$, (\ref{eq:moving-atom}) gives $\MA_\omega(F_q)(\{q_i\})\le b_i+\eta$. The mass vectors in the relatively open neighborhood $A=\{a_i>0:\sum_i a_i=V,\ |a_i-a_i^*|<\eta\ \text{for all }i\}$ therefore satisfy all strict contact inequalities of Proposition~\ref{prop:measures} for $F_q$. This proves nonsolvability simultaneously for these tuples and masses. Choose a top-dimensional affine interior point in each of the coordinate neighborhoods, and shrink to pairwise disjoint relatively compact open subsets $O_i\subset K_i$. The same $A$ works for all their points. For the last assertion, if $\mathcal R=X_o$, all admissible measures are solvable by \cite[Theorem~10.4]{APW}. Otherwise the tests just constructed at a nonregular point give a nonsolvable measure on at most $e+2$ flat points.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}, except the smooth-data refinement]
The implication (i)$\Rightarrow$(ii) and uniqueness follow from \cite[Theorems~8.1 and 10.4]{APW}. The implication (ii)$\Rightarrow$(iii) is immediate. If $x\in X_o\setminus\mathcal R$, Proposition~\ref{prop:movingmass} constructs in $U$ a globally realized certificate with a positive global atom at $x$ and $s\le n_x-d+2$ directions. Proposition~\ref{prop:global} yields a finite envelope with positive mass at $x\notin S$, $|S|=s$, and all constraints in $U$. Proposition~\ref{prop:measures} gives the open family \eqref{eq:family}, ruling out (iii). Corollary~\ref{cor:regularatoms} gives the regular-atomic refinement. The smooth-data equivalence is established in Subsection~\ref{sec:smooth}.
\end{proof}

\subsection{Smooth data and closedness}\label{sec:smooth}
The smooth-data refinement needs only weak closedness on compact supports. We deduce this directly from the global ordered contact comparison of Lemma~\ref{lem:contactset}, without energy differentiability, uniqueness of variational maximizers or an orthogonality theorem on the singular locus.

For a nonempty compact set $K\subset X_o$ and $c\in C(K)$, let $P_K(c)$ be the envelope with upper bound $c$ on $K$ and no constraint off $K$. By (A3) it is continuous and $\omega$-psh and satisfies the constraint. In particular, upper semicontinuous regularization of the supremum does not lose the constraint at points of $K$: the admissible potentials have a common local Lipschitz bound on interior chart neighborhoods by \cite[Theorem~4.14]{APW}, so their supremum satisfies the same bound there. Order and constant-shift covariance give
\begin{equation}\label{eq:nonexp}
 \|P_K(c)-P_K(c')\|_{C(X)}\le \|c-c'\|_{C(K)}.
\end{equation}
Fix $p\in K$. Define the normalized trace set $\mathcal T_K=\{u|_K:u\in\CPSH_\omega(X),\ u(p)=0\}$. For $c\in\mathcal T_K$, the envelope has trace exactly $c$, since a potential realizing $c$ is admissible.

\begin{lemma}\label{lem:compacttrace}
The sets $\mathcal T_K$ and $P_K(\mathcal T_K)$ are compact for the uniform norms on $K$ and $X$ respectively.
\end{lemma}
\begin{proof}
Normalized psh compactness and uniform local Lipschitz estimates (\cite[Proposition~4.22 and Theorem~4.14]{APW}) give boundedness and equicontinuity of the traces on $K$. Pointwise boundedness follows by continuous evaluation at each interior point on the compact normalized psh class (compactness is for pointwise convergence on $X_o$). Cover $K$ by finitely many of the equicontinuity neighborhoods, choose one point of $K$ in each, and use the corresponding Lipschitz bounds to obtain a uniform bound on all of $K$. Thus the traces are relatively compact by Arzel\`a--Ascoli. If $c_j\to c$ uniformly with $c_j\in\mathcal T_K$, \eqref{eq:nonexp} implies $P_K(c_j)\to P_K(c)$ uniformly, and the trace of $P_K(c)$ is $c$, with $c(p)=0$. Since $P_K(c)\in\CPSH_\omega(X)$ by (A3), so $c\in\mathcal T_K$. Hence $\mathcal T_K$ is closed. Its continuous image under $P_K$ is compact.
\end{proof}

\begin{proposition}\label{prop:solutionenvelope}
If $u\in\CPSH_\omega(X)$ and $\MA_\omega(u)$ is supported in a nonempty compact $K\subset X_o$, then $u=P_K(u|_K)$.
\end{proposition}
\begin{proof}
Put $F=P_K(u|_K)$. The potential $u$ is admissible, so $u\le F$, with equality on $K$. Lemma~\ref{lem:contactset} gives $\MA_\omega(F)|_K\ge\MA_\omega(u)|_K$. The latter has the full mass $V_\omega$. By total mass and positivity, $\MA_\omega(F)=\MA_\omega(u)$. Uniqueness in \cite[Theorem~8.1]{APW} gives equality up to a constant; equality on nonempty $K$ fixes the constant.
\end{proof}

\begin{proposition}\label{cor:closedimage}
Let $\mathcal M_V(K)$ be the nonnegative Radon measures of mass
$V=V_\omega$ supported in $K$, and let $\mathcal I_K$ be those admitting
a continuous $\omega$-psh solution. Then $\mathcal I_K$ is weakly compact.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:solutionenvelope}, solutions normalized at
$p\in K$ belong to the compact family $P_K(\mathcal T_K)$. For a weakly
convergent sequence of solvable data, choose a uniformly convergent
subsequence of the normalized solutions. Global weak continuity (A1)
identifies its limit as a solution of the limiting datum. Thus
$\mathcal I_K$ is weakly closed in the compact space
$\mathcal M_V(K)$ and is weakly compact. Here the measure spaces are
metrizable because $K$ is compact metrizable. Uniqueness also shows that
every cluster point of the normalized solutions is the same, so the
normalized inverse on $\mathcal I_K$ is continuous into $C(X)$.
\end{proof}

\begin{theorem}\label{thm:smooth}
If $x\in X_o\setminus\mathcal R$ and $U\subset X_o$ is any open neighborhood of $x$, there is an unsolvable measure of mass $V_\omega$ with regular smooth density compactly supported in $U\cap\mathcal R$. It belongs to a relatively weak-open family of unsolvable measures on a fixed compact subset of $U\cap\mathcal R$. In particular condition (iv) of Theorem~\ref{thm:main} is equivalent to (i)--(iii).
\end{theorem}
\begin{proof}
If $\mathcal R=X_o$, use \cite[Theorem~10.4]{APW}. Otherwise Corollary~\ref{cor:regularatoms} gives a nonsolvable atomic measure of full mass in top-dimensional affine chart interiors in $U$. Choose disjoint compact affine balls contained in these interiors, with the atoms in their interiors. Their union $K_*$ is a compact subset of $U\cap\mathcal R$. Replacing each atom by a normalized smooth nonnegative bump of the same mass in a shrinking ball gives weak convergence to the atomic measure in $\mathcal M_V(K_*)$. By Proposition~\ref{cor:closedimage} the complement of $\mathcal I_{K_*}$ is relatively weakly open, so all sufficiently close bumps remain nonsolvable. Any one of these belongs to the required open family. This completes the proof of Theorem~\ref{thm:main}.
\end{proof}

\section{A hypersurface application}\label{sec:hyp-application}
For hypersurfaces the regularity condition has a direct polyhedral
description. The following consequence illustrates the global
classification without requiring further certificate computations.

\begin{theorem}\label{thm:hyp}
Let $X$ be a connected compact prek\"ahler tropical variety of pure dimension $d\ge1$, in the analytic setting of Theorem~\ref{thm:main}, whose open part is locally modeled on tropical hypersurface fans in dimension $d+1$ with their positive divisor weights. Let $P_x$ denote the local Newton polytope at $x\in X_o$ (up to translation). Then the tropical Calabi--Yau property for a strongly semipositive form is equivalent to the assertion that every $P_x$ is a segment or a triangle.
\end{theorem}
\begin{proof}
By the convex support-function description of a positive balanced codimension-one tropical hypersurface, the local support is the corner locus of the support function of $P_x$ (see \cite{MS}). Equivalently it is the union of normal cones of the positive-dimensional faces of $P_x$. Its maximal cones are dual to the edges of $P_x$. Their linear spans are the hyperplanes perpendicular to the edge directions. Thus their common intersection is $(\Span(P_x-P_x))^\perp$, of dimension $d+1-\dim P_x$. Every translation-invariant direction lies in this intersection, and the corner locus is itself invariant along this subspace. Regularity in codimension one forces lineality dimension at least $d-1$, so $\dim P_x\leq2$. If $\dim P_x=1$, the support is a hyperplane. If $\dim P_x=2$, the transverse one-dimensional fan has a ray for each edge of the polygon and spans a two-dimensional plane. It is a generalized tropical line exactly when there are three rays. Therefore $P_x$ must be a triangle. Conversely either polytope gives the required regular model (no unimodularity assumption). Apply Theorem~\ref{thm:main}. The divisor-weight hypothesis is automatic for locally embedded tropical hypersurfaces with their standard multiplicities.
\end{proof}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}